\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp,amsmath,amssymb,graphicx,array,booktabs,xcolor}
\usepackage[margin=0.80in,headheight=14pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{fancyhdr,lastpage}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Artificial Intelligence and the Resolution of Mathematical Problems: Open Problems, Millennium Prize Problems, ETH, and the GCT-STL Research Architecture},pdfauthor={Renato R. González},pdfsubject={GCT-STL Companion Paper 0, v1.7.5, Integral English Edition}}
\makeatletter
\renewcommand\@biblabel[1]{}
\makeatother
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{03A6}{\ensuremath{\Phi}}
\DeclareUnicodeCharacter{03A9}{\ensuremath{\Omega}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{03C6}{\ensuremath{\phi}}
\DeclareUnicodeCharacter{1D62}{\textsubscript{i}}
\DeclareUnicodeCharacter{2032}{\ensuremath{{}^{\prime}}}
\DeclareUnicodeCharacter{2082}{\textsubscript{2}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\rightarrow}}
\DeclareUnicodeCharacter{21D2}{\ensuremath{\Rightarrow}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2225}{\ensuremath{\parallel}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\land}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{2297}{\ensuremath{\otimes}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{00B2}{\textsuperscript{2}}
\DeclareUnicodeCharacter{00B3}{\textsuperscript{3}}
\begin{document}
\begin{center}
{\small\bfseries GCT-STL PAPER 0 \textbar{} COMPANION TO PAPER I-A (v4.9.3) · INTEGRAL ENGLISH EDITION · PREPRINT}\par\vspace{6pt}
{\small\itshape GCT-STL Research Program · Position Paper · Phase I}\par\vspace{16pt}
{\LARGE\bfseries Artificial Intelligence and the Resolution of Mathematical Problems}\par\vspace{6pt}
{\large\bfseries Open Problems, Millennium Prize Problems, ETH, and the GCT-STL Research Architecture}\par\vspace{10pt}
{\large \textbf{Renato R. González}}\par\vspace{4pt}
{\small Instituto Tecnológico de Santo Domingo (INTEC) · GCT-STL Research Program}\par\vspace{4pt}
{\small Original draft: October 2026 \textbar{} English preprint edition v1.7.5 \textbar{} Scientific revision: 24 November 2026}\par
\end{center}
\vspace{8pt}
\textbf{Abstract.} The emergence of artificial intelligence systems capable of producing candidate results on open mathematical problems is transforming the scale, velocity, and organization of scientific discovery. Following the September and October 2026 announcements concerning the Navier--Stokes equations and a catalogued collection of 372 result families in 722 manuscripts, a manuscript attributed to an AI system was released on October 25--26, 2026 proposing to refute the Exponential Time Hypothesis (ETH) via a deterministic subexponential algorithm for counting satisfying assignments of k-CNF formulas. The scope formalized in Lean 4 and independent scholarly review must be rigorously distinguished from the headline claim of the preprint and its community acceptance. Serving as a companion paper to the foundational Paper I-A (v4.9.3) (González, 2026a), this executive position paper preserves the analysis of P versus NP and of TSPdec as a canonical NP-complete witness problem, and examines why ETH implies P ≠ NP whereas its eventual negation (¬ETH) settles neither direction. Within the four-system architecture of GCT-STL, we analyze the reductions TSPdec ≤mp 3-SAT and 3-SAT ≤mp TSPdec, the formal separation in Theorem 3 between the canonical computational entropy of the full Boolean assignment space (D5CAN) and the operational support actually explored (D5OP), the Full STL Tensorial Coupling Principle on the second-order canonical signature R0 = TVGraw (distinguishing it from the prospective third-order lift S ⊗ T ⊗ L), and the open obligations F1/F2 along an ETH-independent route. We advocate a decomposable, AI- assisted (AAI) research architecture governed by GV\&V---including SMS and focused evidence synthesis, the Double Statement Audit (PVV- 3), Lean kernel certification, and independent human review---without treating the announced ETH claim as settled fact or attributing to the GCT-STL program a completed proof of P ≠ NP.


\section{Introduction}\label{introduction}

Artificial intelligence is increasingly involved not only in solving established mathematical exercises, but also in proposing conjectures, algorithms and formal arguments at the frontier of open research. The 2026 announcements concerning Navier--Stokes and the Exponential Time Hypothesis (ETH) offer timely case studies of a more general question: how can a mathematical community distinguish productive machine-generated exploration from justified, reproducible and scientifically accepted knowledge? ETH is not itself a Millennium Prize Problem; its relevance here arises from its relationship to satisfiability algorithms and the P versus NP question.

This article is a conceptual and methodological companion to González (2026a), Paper I-A v4.9.3, which establishes the foundational representations and open proof obligations of the GCT-STL Research Program. Paper 0 does not duplicate a proof of P ≠ NP. Instead, it examines the epistemological and gnoseological consequences of AI-assisted mathematics, using the reported ETH development to illuminate the need for explicit statement-fidelity controls, independent review, verifiable provenance and carefully bounded mathematical claims.

The argument proceeds from the contemporary AI-mathematics context and the Millennium Prize setting to TSPdec, ETH and the F1/F2 route of GCT-STL, before presenting its decomposable research architecture, adversarial proof workflow and implications for scientific governance. The outcome sought is an auditable research methodology, not the certification of a purported solution to an open complexity problem.

\subsection{Methodological scope and evidence boundaries}\label{methodological-scope-and-evidence-boundaries}

This position and scientific-reflection article is informed by a focused, critically appraised evidence synthesis with explicitly declared boundaries. Its corpus includes primary research papers, technical documentation, methodological standards and relevant independent expert assessment. Searches that require authenticated institutional subscriptions were not exhaustive; some mutable repository references were not frozen to immutable commits. Consequently, this paper makes no claim to comprehensive PRISMA-style coverage (Page et al., 2021) and does not independently certify the ETH preprint. Systematic-review and mapping-study guidelines (Kitchenham \& Charters, 2007; Petersen et al., 2015) inform the methodological framing; their citation does not imply that a full systematic review or mapping study was performed. Evidence is used for contextualization, statement-fidelity analysis and methodological critique, not as a substitute for mathematical proof.

\section{1. A Headline That Marks a Shift in Scientific Regime}\label{a-headline-that-marks-a-shift-in-scientific-regime}

For much of the recent history of artificial intelligence applied to mathematics, progress was measured through carefully bounded benchmarks: competition problems, formal proofs of known theorems, or curated test suites designed to evaluate symbolic reasoning. That phase has not disappeared, but in the final quarter of 2026 the discussion shifted to a fundamentally different scale. The central question moved from asking whether an AI system could solve a difficult exercise to asking what happens when neuro-symbolic systems participate directly at the frontier of open mathematical research.

This shift is illustrated by reports of frontier AI systems producing candidate mathematical arguments and accompanying formal proof artifacts. OpenAI (2026c) describes results produced by an internal frontier model and released with Lean formalizations for a subset of the collection. These reports motivate workflows combining AI-assisted search, symbolic reasoning and proof checking, but they do not establish that every frontier model has the same internal architecture or that such workflows guarantee valid research-level conclusions.

The episode motivating this reflection was reported in the scientific press. The OpenAI Research Catalog dated 6 October 2026 lists 372 result families across 722 manuscripts (OpenAI, 2026g). These are counts of catalogued material, not independently accepted theorems. The collection spans fields from algebra and number theory to mathematical logic and theoretical computer science. OpenAI (2026c) characterized the release as a broad collection of new mathematical findings and noted that it had consulted an independent Advisory Group on Mathematics and Artificial Intelligence hosted at the Institute for Advanced Study in Princeton (OpenAI, 2026b) to establish responsible communication standards and evaluation practices.

The significance of this development lies not merely in the volume of problems addressed, but in the convergence of scale, heuristic autonomy, and formal verification. Numerous findings were accompanied by proofs encoded in Lean, an interactive theorem prover whose kernel checks that a proof term satisfies a formal proposition within dependent type theory (de Moura et al., 2015). Yet the immediate response of the mathematical community demonstrated that producing formal derivations and producing validated, understood mathematical knowledge are not identical activities. The public release history records the withdrawal of three manuscripts on 7 October 2026 following an identified sign error and its effect on dependent results (OpenAI, 2026f). These documented corrections illustrate why mathematical proof checking and statement correspondence require distinct scrutiny.

\[Proof(T') = valid\mspace{6mu} \nRightarrow \mspace{6mu}\left( T' \equiv T_{intended} \right).\]

The emerging challenge is subtle yet decisive for contemporary epistemology: a machine-checked proof may be impeccably valid for a weakened or altered proposition T′ and still fail to establish the theorem T asserted in the manuscript prose or required as a premise by a larger theoretical architecture. For any ambitious research program, this asymmetry compels a redesign of the engineering of scientific work, integrating the power of AI-assisted discovery without erasing the boundaries among hypothesis, empirical evidence, mathematical theorem, formal certification, and community acceptance (González, 2026a).

\section{2. The Millennium Prize Problems as a Stress Test for AI-Assisted Mathematics}\label{the-millennium-prize-problems-as-a-stress-test-for-ai-assisted-mathematics}

The Millennium Prize Problems formulated by the Clay Mathematics Institute (CMI) in 2000 constitute the most demanding stress test for this change of regime (Clay Mathematics Institute, n.d.-a). Their historical purpose was never to offer isolated puzzles, but to mark structural frontiers of mathematical knowledge. In September 2026, OpenAI (2026a) announced an AI-assisted demonstration addressing singularity formation in the Navier--Stokes existence and smoothness problem, accompanied by analytical exposition and Lean verification. Days later, the Clay Mathematics Institute (2026a) emphasized that the mathematical community needed time to interrogate and assimilate the underlying innovations while keeping the official status of the problem under rigorous evaluation.

This institutional caution illustrates a fundamental methodological distinction. CMI rules require publication in peer-reviewed venues of global standing, a minimum two-year scrutiny period, and broad consensus across the mathematical community before conferring definitive recognition (Clay Mathematics Institute, 2018). The ETH result, which was announced in October, as we will discuss in §4.3, represents a development related to complexity theory and, tangentially, to the P vs. NP Millennium Prize Problem. In contemporary AI-assisted research, it is essential to separate four epistemic states that media enthusiasm frequently collapses: (1) a candidate result proposed by a human--AI system, (2) a reviewable mathematical proof written in standard mathematical prose, (3) a kernel-certified formalization of a proposition encoded in Lean 4, and (4) scientific acceptance of the semantic adequacy and true scope of the result and independent peer evaluation.

\section{3. From the Olympiad to the Frontier: What Changed in Mathematical AI}\label{from-the-olympiad-to-the-frontier-what-changed-in-mathematical-ai}

The advances of 2026 build upon clear neuro-symbolic precursors such as AlphaGeometry, which solved Olympiad-level geometry problems by combining generative neural models with symbolic deductive engines without relying on prior human demonstrations for each instance (Trinh et al., 2024). Nevertheless, there is a qualitative leap between a competition benchmark and an open frontier problem. In an Olympiad exercise, the problem statement is guaranteed to be well-formed and the correctness criterion is fixed in advance. At the frontier of open research, the AI output simultaneously generates the candidate theorem and the scientific burden of auditing whether its definitions harbor degeneracies, hidden tautologies, or illegitimate narrowings of scope (Cepelewicz, 2026; OpenAI, 2026f).

When the rate of synthetic generation of lemmas and manuscripts exceeds human capacity for linear reading, the methodological response can be neither uncritical acceptance nor defensive rejection of AI. The solution lies in transforming the design unit of scientific work: decomposing a frontier problem into a modular architecture of artifacts, provenance contracts, and verification and validation gates in which no layer can usurp the epistemic authority of another (González, 2026a; González, 2026b).

\section{\texorpdfstring{4. P versus NP, \(\mathbf{TS}\mathbf{P}_{\mathbf{dec}}\), and the Announced ETH Refutation}{4. P versus NP, TSPdec, and the Announced ETH Refutation}}\label{p-versus-np-mathbftsmathbfp_mathbfdec-and-the-announced-eth-refutation}

\subsection{4.0 The Classical P versus NP Question}\label{the-classical-p-versus-np-question}

Among the Millennium Prize Problems, the P versus NP problem asks whether every decision language whose positive certificates can be verified in polynomial time by a deterministic Turing machine (class NP) can also be decided in polynomial time without a certificate (class P) (Cook, 1971; Cook, 2000; Papadimitriou, 1994; Arora \& Barak, 2009; Sipser, 2012).

The classical inclusion P ⊆ NP is established. Accordingly, P = NP holds if and only if the reverse inclusion NP ⊆ P can be proved. Conversely, P ≠ NP requires exhibiting a language in NP \textbackslash{} P or establishing a logically equivalent non-membership theorem. Failure to prove NP ⊆ P does not by itself demonstrate P ≠ NP; the two possible class relationships remain open.

\subsection{4.1 TSP\_dec as the Canonical Witness Problem and Its Barriers}\label{tsp_dec-as-the-canonical-witness-problem-and-its-barriers}

In the mathematical foundation of the GCT-STL program established in Paper I-A (v4.9.3) (González, 2026a), the decision version of the Traveling Salesman Problem, denoted TSPdec, is adopted as the canonical NP-complete representative (Karp, 1972; Garey \& Johnson, 1979). Given a well-formed instance I = (N, D, K) with N cities, nonnegative cost matrix D, and decision threshold K (binary-encoded as x = enc(I) with primary input size n = \textbar x\textbar), the program employs the canonical polynomial pipeline TSPdec ≤mp 3-SAT → 3-CNF to materialize an exact Boolean artifact φ\textsubscript{I} = Φ\_HAM ∧ Φ\_EDGE ∧ Φ\_DIST (González, 2026a).

\[\left( {TSP}_{dec} \in NP \land NP\text{-}hard \right) \nRightarrow {TSP}_{dec} \notin P\]

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=6.48in,height=0.63\textheight,keepaspectratio]{figures/figure01.png}
\par\smallskip
{\small\itshape Figure 1. The NP-completeness of TSP\_dec as the intersection of NP and NP-hard; P versus NP remains open.\par}
\end{minipage}
\end{center}

Figure 1 places TSP\textsubscript{dec} in NP ∩ NP-hard, the class of NP-complete decision problems. Membership in NP follows from polynomial-time verification of a proposed tour; hardness follows, for example, from the classical polynomial reduction Hamiltonian Cycle ≤\_p TSP\textsubscript{dec}. This direction of reduction establishes hardness, whereas the canonical TSP\textsubscript{dec} ≤\_p 3-SAT reduction used to construct the GCT-STL logical artifact serves a different representational purpose. The inclusion P ⊆ NP is classical, but the diagram deliberately does not assert that P and NP-complete problems are disjoint or that P ≠ NP has been established.

\subsection{4.2 Why TSP\_dec Is the Canonical Witness for P versus NP}\label{why-tsp_dec-is-the-canonical-witness-for-p-versus-np}

The selection of TSPdec is motivated by the fact that it brings together, within a single decision framework, a metric-semantic structure (S), an exact Boolean syntactic interface (L), and a deterministic execution channel (T). However, Paper I-A establishes as a strict claim boundary that NP-completeness is a class-wide reducibility status and does not by itself constitute a computational time lower bound. Furthermore, any mature proof strategy toward P ≠ NP must undergo an explicit audit against the three principal metatheoretical barriers of complexity theory---relativization (Baker et al., 1975), natural proofs (Razborov \& Rudich, 1997), and algebrization (Aaronson \& Wigderson, 2009)---while carefully distinguishing its observables from methodological lessons drawn from the Poincaré Conjecture, the first Millennium Prize Problem to be resolved through Perelman's work (Perelman, 2002; Morgan \& Tian, 2007).

\subsection{4.3 The Exponential Time Hypothesis (ETH): Why Its Announced Negation Does Not Decide P versus NP}\label{the-exponential-time-hypothesis-eth-why-its-announced-negation-does-not-decide-p-versus-np}

Formulated by Impagliazzo and Paturi (2001), the Exponential Time Hypothesis (ETH) postulates that worst-case 3-SAT admits no deterministic algorithm running in subexponential time 2\textsuperscript{o(ν)} in the number ν of Boolean variables. There is an elementary logical asymmetry between ETH and the Millennium Problem:

\[ETH \Rightarrow P \neq NP,\quad\quad\neg ETH \nRightarrow (P = NP),\quad\quad\neg ETH \nRightarrow (P \neq NP).\]

Why this implication is asymmetric. If P = NP, then 3-SAT would have a polynomial-time deterministic decision algorithm, and polynomial time is subexponential in the number ν of Boolean variables (under the standard explicit formula-size convention for ETH). Thus ETH rules out P = NP, so ETH implies P ≠ NP. The converse does not follow: P ≠ NP rules out polynomial time, whereas ETH also rules out algorithms with subexponential running time 2\textsuperscript{o(ν)}. An intermediate regime---superpolynomial but subexponential time---is logically compatible with P ≠ NP and ¬ETH.

Consequently, a sound refutation of ETH would remove a stronger lower-bound hypothesis but would not, by itself, settle whether P = NP or P ≠ NP. An algorithm running in time 2\textsuperscript{o(ν)} need not run in polynomial time. This logical distinction is separate from the question whether the announced 2026 proof, the Lean formalization and its bit-complexity accounting are correct.

\subsection{4.4 ETH-Independent Premises and Theorem 3}\label{eth-independent-premises-and-theorem-3}

Paper I-A (v4.9.3) (González, 2026a) supports a carefully bounded conclusion: the F1/F2 proof route does not use ETH among its declared premises. Such premise-level independence does not establish universal stability of GCT-STL observables under a possible ETH refutation. First, the specified canonical reduction TSPdec ≤mp 3-SAT materializes a formula φ\textsubscript{I} for which Paper I-A reports ν(I) = Ω(N²) and O(N³ log N) under its declared encoding and polynomial-weight conditions; consequently, a runtime bound of 2\textsuperscript{o(ν(I))} for the materialized 3-CNF does not, without additional uniformity and size-transfer assumptions, imply a \(2^{o(N)}\) bound in the city count N, much less a polynomial-time algorithm in n = \textbar enc(I)\textbar.

Second---and decisively---, Theorem 3 of Paper I-A surgically separates two quantities that combinatorial intuition often conflates (González, 2026a): the canonical computational entropy of the complete Boolean assignment space, \(D5_{CAN}(I) = \log_2 |\{0,1\}^{\nu(I)}| = \nu(I)\), and the operational computational entropy effectively reached or evaluated by a specific deterministic procedure A, defined as \(D5_{OP}(A,I) = \log_2 \max\{1, |E_A(I)|\}\).

\[\begin{gathered}0 \leq D5_{OP}(A,I) \leq D5_{CAN}(I) = \nu(I),\\ \nu(I) \in \Omega\left( N^{2} \right) \cap O\left( N^{3}\log N \right)\\ \text{(specified encoding and weight assumptions).}\end{gathered}\]

\section{5. GCT-STL: Decomposable Research Architecture}\label{gct-stl-decomposable-research-architecture}

The GCT-STL program has a structural genealogy in the unified three-dimensional software-complexity metric of González (1995)---which articulated three complexity domains through a trilinear form evaluated by a determinant and discussed the asymptotic behavior of decisional-level entropy (a historical lineage distinguished from the separately defined canonical D9 entropy in Paper I-A), combined with classical computational complexity, polynomial reductions (Cook, 2000), Shannon information theory (Shannon \& Weaver, 1949; Cover \& Thomas, 2006), statistical mechanics of combinatorial ensembles (Monasson et al., 1999; Theorem 2 for D7CAN), information geometry (Amari, 2016; Ruppeiner, 1995), and the obstruction philosophy of Geometric Complexity Theory (Mulmuley \& Sohoni, 2001).

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=4.56in,height=0.63\textheight,keepaspectratio]{figures/figure02.png}
\par\smallskip
{\small\itshape Figure 2. Six complementary research strands constituting the conceptual basis of GCT-STL.\par}
\end{minipage}
\end{center}

To prevent a numerical pattern, a heuristic signal, or an AI-generated proof sketch from being illegitimately promoted to a separation theorem, Paper I-A (v4.9.3) organizes the research program into four scientific systems and two transversal support layers grounded in strict ontological, logical, methodological, metalogical, and gnoseological distinctions (Bunge, 1977, 1983; Kleene, 1952; Popper, 1959; González, 2026a):

\begin{center}
\begin{minipage}{\linewidth}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.235\linewidth}>{\raggedright\arraybackslash}p{0.19\linewidth}>{\raggedright\arraybackslash}p{\dimexpr0.425\linewidth-6\tabcolsep\relax}@{}}
\toprule
\textbf{Component} & \textbf{Designation in Paper I-A} & \textbf{Primary category} & \textbf{Scientific role and epistemic boundary} \\
\midrule
System I & Fundamental Mathematical Representation & Ontological--Mathematical & TSPdec/3-CNF, traces, D1--D9, SourceMap, Theorems 1--3; R0 to R1 and R0 to R2 to R3, open tensorial coupling. \\
System II & Logical and Computational-Complexity Formal & Logical \& Metalogical & Cost\_STL, P\_STL/NP\_STL, F1--F4, UR3, obstruction/transfer theorems and F\_comp; theorem-level authority. \\
System III & Computational-Heuristic-Experimental and Simulation & Methodological \& Epistemological & MCMC, finite-size analysis, ablations, negative controls, UR1/UR2; experimental evidence is not a universal theorem. \\
System IV & Mathematical and Symbolic Formalization \& Certification & Metalogical \& Epistemic & Lean 4 and axiom/statement audits; proof-term checking does not establish informal semantic correspondence. \\
Layer A\_AI & AI-Assisted Neuro-Symbolic Discovery & Gnoseological (transversal) & Hypotheses, adversarial PROVE/BREAK, Lean translation; no self-certification of critical obligations. \\
Layer G\_V\&V & Program-Wide Verification, Validation and Statement-Audit & Governance (transversal) & PVV gates, SMS/focused synthesis, double statement audit, independent review and publication boundary. \\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=5.104in,height=0.63\textheight,keepaspectratio]{figures/figure03.png}
\par\smallskip
{\small\itshape Figure 3. Four GCT-STL scientific systems and the transversal A\_AI and G\_V\&V support layers; diagrammatic roles do not establish F1 or F2.\par}
\end{minipage}
\end{center}

\section{6. System I --- Canonical Representation and End-to-End Provenance}\label{system-i-canonical-representation-and-end-to-end-provenance}

\subsection{6.1 Canonical Signature R0 and End-to-End Source Provenance}\label{canonical-signature-r0-and-end-to-end-source-provenance}

In AI-assisted mathematics, data traceability must expand into end-to-end knowledge provenance (National Academies of Sciences, Engineering, and Medicine, 2019; Novak \& Cañas, 2008; Tabassi, 2023; World Wide Web Consortium, 2013). No descriptor Dᵢ in System I is admitted without its corresponding contract in the Provenance Bundle defined below. Likewise, the scientific process requires five distinct and auditable layers of provenance: scientific, descriptor, claim, proof and process provenance.

\[\mathcal{P}_{STL}\  = \ (\mathcal{P}_{MTD},\ \mathcal{P}_{THM},\ \mathcal{P}_{STRUCT},\ SourceMap)\]

Scientific provenance → Descriptor provenance → Claim provenance → Proof provenance → Process provenance

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=6.5in,height=0.63\textheight,keepaspectratio]{figures/figure04.png}
\par\smallskip
{\small\itshape Figure 4. R0 canonical tensorial signature, source-specific provenance and the SourceMap contract.\par}
\end{minipage}
\end{center}

Paper I-A (González, 2026a, §§4.3.1--4.3.5) constructs the canonical raw signature R0 from nine descriptors under the Provenance Bundle and its SourceMap contract. The machine/trace channel supplies D1--D4; theorem-origin authority supplies D5, D7 and D9; and structural/artifact evidence supplies D6 and D8. SourceMap associates each coordinate with its authorized primary provenance, not a fourth independent source. Cross-dependencies remain explicit: D9 relies on the exact artifact and D8 as well as its theorem-origin authority. With rows Y1--Y3 and columns S, T and L, the signature is:

\[R_{0} = T_{VG}^{raw} = \begin{bmatrix}
D6_{CAN} & D2 & D1 \\
D8_{CAN} & D4 & D3 \\
D7_{CAN} & D5_{CAN} & D9_{CAN}
\end{bmatrix} \in \mathbb{R}^{3 \times 3}.\]

The canonical entropic row is Y3 = (D7\_CAN, D5\textsubscript{CAN}, D9\_CAN) = H\_CAN. Only Y3 is intrinsically entropic: the full R0 tensor is not identical to H\_CAN. In particular, the temporal entry (Y3, T) remains D5\textsubscript{CAN} rather than the algorithm-dependent D5\textsubscript{OP}. Matrix placement records the resolution/domain architecture; SourceMap records provenance. The branched transformations R0 → R1 and R0 → R2 → R3 are separate downstream constructions, as shown in Figure 5.

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=5.46935in,height=0.63\textheight,keepaspectratio]{figures/figure05.png}
\par\smallskip
{\small\itshape Figure 5. Branched representation architecture: R0 → R1 and R0 → R2 → R3.\par}
\end{minipage}
\end{center}

The architecture is branched rather than linear. R1 = L\_VG is a componentwise logarithmic scale complement of the raw signature R0; R2 = T\_VG\^{}H is a separate canonical information-theoretic lift of R0, and R3 = R\_VG is the exact-envelope normalization of R2. In particular, the entropic vector H\^{}CAN is the Y3 row of R0 and must not be conflated with the full R2 tensor. No representation is declared universally superior; transferring a claim across representations requires explicit hypotheses and a representation-preserving argument. Numerical agreement across layers is exploratory evidence and not logical equivalence (González, 2026a, §4.5).

\subsection{6.2 ETH and the Canonical R0 Interface}\label{eth-and-the-canonical-r0-interface}

The canonical second-order signature R0 = T\textsubscript{VG}\textsuperscript{raw}, constructed in Paper I-A (§4.3), contains nine descriptors under heterogeneous provenance contracts. Section 6.1 above develops its SourceMap interface and matrix, and §6.2 examines why ETH-related algorithmic claims do not, by themselves, change the canonical R0 representation or produce a computational lower bound (González, 2026a).

Paper I-A treats the Full STL Tensorial Coupling Principle as an OPEN, falsifiable hypothesis concerning the jointly coupled signature R0. It does not follow from the presence of a 3×3 representation that a non-additive obstruction exists. A proposed third-order lift S ⊗ T ⊗ L remains distinct from the established second-order R0 (González, 2026a, §§4.3--4.4).

As Appendix D.8 of Paper I-A explicitly establishes, the coordinate occupying cell (Y3, T) of R0 = TVGraw is exclusively D5CAN, and the model never assumes that every deterministic algorithm must enumerate that exhaustive support. A subexponential deterministic procedure A* would not, by its runtime bound alone, establish D5OP(A\emph{, I) = o(D5CAN(I)). That stronger relation would require a separately justified support bound \textbar E\_A}(I)\textbar{} ≤ 2\textsuperscript{o(ν(I))}, a declared meaning of ``explored assignment,'' and a sound relation between the algorithm on φ\textsubscript{I} and E\_A*(I). The definitional inequality of Theorem 3 accommodates such a support bound if independently established without altering either the canonical signature R0 = TVGraw or the formulation of the Full STL Tensorial Coupling Principle (González, 2026a).

The Representation Adequacy Principle (RAP) in Paper I-A (§4.3.8.1) governs claims inferred from the canonical GCT-STL representation R0. A mathematical property O(R\_VG(I)) of the representation, built from its declared computational and artifact-provenance sources, does not by itself imply a property of the underlying deterministic TSP\textsubscript{dec} computation. Any such inference requires a proved, property-specific preservation or reflection relation whose hypotheses and conclusion match the intended computational claim. Accordingly, even a validated ETH-related algorithmic result for CNF formulas would neither redefine the canonical D5\textsubscript{CAN}(I) = ν(I) coordinate nor prove the existence or absence of an obstruction in R0. RAP here is an adequacy requirement, not an already certified transfer theorem.

The operational descriptor D5\textsubscript{OP}(A,I) = log₂(max\{1,\textbar E\_A(I)\textbar\}) requires an explicit interpretation of assignments actually reached or evaluated by procedure A on the materialized formula φ\textsubscript{I}. A running-time bound alone, stated for an abstract \#SAT or SAT algorithm, does not identify the appropriate E\_A(I) or connect the algorithm to the TSP-derived canonical artifact. When explicit complete-assignment evaluations are charged individually, a suitable runtime bound can constrain their number; such a conclusion still requires the corresponding operational contract and size translation. The analysis must distinguish n = \textbar enc(I)\textbar, N (TSP cities), ν(I) (CNF variables), M(I) (clauses), and ℓ\textsubscript{CNF}(I) = \textbar enc\_CNF(φ\textsubscript{I})\textbar{} (encoded formula length). For ETH-related consequences, the growth of these parameters and the counting-to-decision interface must be justified, rather than inferred from NP-completeness or the existence of R0.

\section{7. System II --- The Open F1--F4 Obligations Along an ETH-Independent Route}\label{system-ii-the-open-f1f4-obligations-along-an-eth-independent-route}

\subsection{7.1 The Minimal F1--F4 Proof Route and Its Open Obligations}\label{the-minimal-f1f4-proof-route-and-its-open-obligations}

In System II of Paper I-A (González, 2026a), the internal classes P\textsubscript{STL} and NP\textsubscript{STL} are defined by explicit resource accounting: Cost\_STL(M,x) = T\_M(x) + T\_buildProv(M,x) + T\_Φ(M,x) + Size(STLSignature(M,x)). Obstruction diagnostics such as determinants, permanents, orbit distances or Fisher--Ruppeiner curvature are excluded from these foundational class definitions to avoid circularity. The minimal route towards the classical P versus NP separation is expressed by four public statements:

\[\begin{gathered}\left( F1:P \subseteq P_{STL} \right) \land \left( F2:{TSP}_{dec} \notin P_{STL} \right) \\ \land \left( F3_{std}:{TSP}_{dec} \in NP \right) \Rightarrow (F4:P \neq NP).\end{gathered}\]

Whereas F3,std is a standard NP-membership fact (its program-specific Paper I-D certification status requires separate artifact verification), both F1 and F2 remain explicitly open theorem obligations (OPEN) in Paper I-A:

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=6.132in,height=0.63\textheight,keepaspectratio]{figures/figure06.png}
\par\smallskip
{\small\itshape Figure 6. F1-DTM representation obligation and conditional F1--F4 logical route; F1 and F2 remain OPEN.\par}
\end{minipage}
\end{center}

Decomposition of F1 (F1-DTM): Requires constructively proving that for every polynomial-time deterministic Turing machine there exists a uniform transformation into the canonical STL representation that preserves accept/reject semantics, maintains compiler totality, and polynomially bounds CostSTL as a function of n = \textbar x\textbar.

Decomposition of F2 and the Full STL Tensorial Coupling Principle: F2 states that no deterministic machine deciding TSPdec with a total STL representation can satisfy \(Cost_{STL}(M,x) \leq c \cdot (1+|x|)^k\) for all encoded inputs x (incorporating the factor \((1+|x|)^k\) for the empty-input quantifier domain established in §5.4 of Paper I-A v4.9.3). Under the Full STL Tensorial Coupling Principle anchored to the second-order canonical signature R0 = TVGraw (OSTL(I) = FN(S, T, L; IST, ISL, ITL, ISTL)), any candidate obstruction---including its metatheoretical implications explored prospectively in Fcomp over the full logical domain vector L = (D1, D3, D9CAN)T coupled to S and T---is not assigned to an isolated marginal coordinate, but must traverse the complete theorem chain in System II: candidate pattern (Sys III) → UR3 → Obstruction Theorem → Representation Transfer → F2c → F2.

\subsection{7.2 Definitional Class Relations and Conditional Separability}\label{definitional-class-relations-and-conditional-separability}

Figure 7 compares the definitional starting configuration with a conditional post-F1--F4 state. Initially, \(P_{STL} \subseteq P\ \) and \(NP_{STL} \subseteq NP\) follow from the stated class definitions; no cross-inclusion between P and NP\textsubscript{STL} is assumed. F1 would add \(P \subseteq P_{STL}\), yielding \(P = P_{STL}\). A separate verifier-correspondence theorem could additionally establish \(NP = NP_{STL}\), but is not a premise of F4. Under F1 and F2, \(TSP_{dec}\) lies outside P\textsubscript{STL}; together with F3\textsubscript{std}, the witness belongs to \(NP \smallsetminus P\), and F4 yields \(P \neq NP\). With the additional verifier bridge, this witness also belongs to \(NP_{STL} \smallsetminus P_{STL}\). These conclusions are conditional: F1 and F2 remain OPEN, and the verifier bridge requires independent proof.

\begin{center}
\begin{minipage}{\linewidth}\centering
\includegraphics[width=6.48in,height=0.63\textheight,keepaspectratio]{figures/figure07.png}
\par\smallskip
{\small\itshape Figure 7. Definitional STL-class inclusions and the conditional post-F1--F4 separability configuration.\par}
\end{minipage}
\end{center}

\paragraph{7.2.1 NP-Complete Witness Sufficiency versus Representational and Inferential Adequacy}\label{np-complete-witness-sufficiency-versus-representational-and-inferential-adequacy}

A single NP-complete decision language suffices as a logical witness for P versus NP: since TSP\textsubscript{dec} is NP-complete, proving TSP\textsubscript{dec} ∉ P would establish P ≠ NP. The universal quantification over NP is supplied by the classical reductions L ≤\_m\^{}p TSP\textsubscript{dec} for every L ∈ NP, not by the forward reduction TSP\textsubscript{dec} ≤\_m\^{}p 3SAT used in Paper I-A to construct the instance-specific 3-CNF artifact φ\textsubscript{I}. In this second chain, 3-SAT denotes a decision problem and 3-CNF the syntactic form of the materialized formula; they are not interchangeable theorem targets.

This logical sufficiency does not imply representational or inferential sufficiency. The canonical R0 = T\textsubscript{VG}\textsuperscript{raw} is a provenance-controlled 3×3 signature of selected instance, artifact and machine-derived quantities. Its construction does not establish that any representation-level obstruction is a deterministic-time lower bound, nor that properties of arbitrary 3-CNF instances transfer to the restricted image of the TSP compiler. The necessary adequacy and reflection/preservation hypotheses must be specified for the exact property invoked; global injectivity of R0 is not demanded by definition.

Under the frozen cost definitions, P\textsubscript{STL} ⊆ P because Cost\_STL includes ordinary deterministic running time. F1: P ⊆ P\textsubscript{STL} remains OPEN; if proved, it would give P = P\textsubscript{STL}. F2: TSP\textsubscript{dec} ∉ P\textsubscript{STL} also remains OPEN, and without F1 would not exclude a polynomial-time classical decider that lacks a suitably efficient STL realization. F3\textsubscript{std}: TSP\textsubscript{dec} ∈ NP is independent. Thus F1 ∧ F2 ∧ F3\textsubscript{std} ⇒ P ≠ NP is a valid conditional bridge, not a completed proof. An additional verifier-correspondence result linking NP\textsubscript{STL} to NP is not a premise of this minimal F4 route.

The program accordingly treats full tensorial coupling as an OPEN structural hypothesis. Any candidate obstruction must pass an appropriate universal theorem and property-specific representation-to-computation transfer, including F2c, before it can support F2. UR3 is required when assumed by the chosen route; other universal routes must disclose their alternative premises. All complexity bounds are stated in n = \textbar enc(I)\textbar{} and cannot silently substitute the city count N, variable count ν or clause count M. The research program does not require a universal R0 representation of all NP languages as an additional hypothesis of F4.

\subsection{7.3 ETH and System II --- Premise Independence, Not Proof Closure}\label{eth-and-system-ii-premise-independence-not-proof-closure}

The 2026 ETH announcement does not alter the stated logical form of System II: F1 and F2 invoke no ETH premise, while F3\textsubscript{std} is a standard NP-membership fact and F4 is conditional on their conjunction. The absence of ETH from these premises does not establish F1, F2, a uniform obstruction, or robustness across all admissible instances. System II requires explicit quantifiers, universalization and an obstruction-to-resource transfer theorem before an experimental or geometric pattern could support F2. The mathematical and Lean-specific scope of the ETH announcement is assessed separately in §9.2 (González, 2026a).

\section{8. System III --- Computational, Heuristic, Experimental and Simulation Research}\label{system-iii-computational-heuristic-experimental-and-simulation-research}

\subsection{8.1 Exploratory Diagnostics and the Interface with System II}\label{exploratory-diagnostics-and-the-interface-with-system-ii}

The Computational-Heuristic-Experimental and Simulation System (System III) investigates candidate structural effects suggested by the canonical STL descriptors and their downstream representations. Its role is explicitly exploratory: finite-instance experiments may reveal patterns worth proving, reject weak conjectures, and detect dependence on the input generator, but cannot establish a uniform complexity-theoretic lower bound. The program uses reproducible simulations, controlled families of TSP\textsubscript{dec} instances, Monte Carlo and Markov chain Monte Carlo strategies where justified, finite-size scaling, independent replications, ablations and negative controls. These are methodological instruments, not substitutes for quantifiers over all admissible inputs and deterministic machines (González, 2026a; Monasson et al., 1999; Oberkampf \& Roy, 2010).

The operational interface between Systems III and II is a candidate-and-refutation channel: System III may submit a precisely stated empirical regularity, a counterexample or a proposed invariant; System II must separately supply admissibility hypotheses, universality, robustness, representation transfer and a formal obstruction theorem before using that candidate in a proof. Negative experimental findings are valuable because they expose failed statements early, while positive findings remain conjectural until this theorem-level bridge is established.

\subsection{8.2 ETH and the Limits of Finite Computational Evidence}\label{eth-and-the-limits-of-finite-computational-evidence}

The announced ETH result illustrates why such a separation is necessary. Even extensive computational evidence that a candidate algorithm performs well on sampled satisfiability instances cannot establish its asymptotic worst-case complexity. Conversely, the existence of a rigorously analyzed subexponential algorithm for a formal language would be a mathematical result that cannot be dismissed by opposing finite simulations. GCT-STL therefore evaluates experimental observables only within their explicitly sampled universe, encoded size conventions and provenance contract. Discrepancies among S, T and L descriptors can motivate falsifiable full-coupling hypotheses, but evidence from an ablation or a numerical orbit diagnostic does not independently imply F2.

\section{9. System IV --- Mathematical and Symbolic Formalization and Certification}\label{system-iv-mathematical-and-symbolic-formalization-and-certification}

\subsection{9.1 Formal Certification and Statement Correspondence}\label{formal-certification-and-statement-correspondence}

System IV formalizes precisely stated mathematical propositions in Lean 4 or another trusted proof assistant. Its kernel checks a proof term against the encoded theorem under the declared axioms and definitions; this does not, by itself, establish that the encoded statement matches its intended informal meaning. A release-quality result also requires checks of semantic correspondence, totality, quantifier scope, reduction fidelity, input-size variables and the computational cost model (de Moura et al., 2015; González, 2026a).

For GCT-STL, System IV can check separately the syntactic formation of the provenance bundle, formal properties of the raw R0 signature and the exact statements needed for an F1 compiler, a proposed F2 obstruction or a transfer theorem. The Double Statement Audit (PVV-3) compares the human proposition with its formal counterpart before and after formalization; the formal kernel check certifies only the latter. The certification chain must make hidden axioms, vacuous hypotheses, assumptions of totality, quantifier scope and the input-size variables n, N and ν visible. Neither a compiling Lean module nor a visually persuasive figure is automatically a proof of F1, F2 or P ≠ NP.

\subsection{9.2 The ETH Preprint, Lean Scope and Mathematical Verification}\label{the-eth-preprint-lean-scope-and-mathematical-verification}

On October 25 and 26, 2026, OpenAI publicly released a preprint and a Lean repository claiming to refute ETH via a deterministic, polynomial-space exact-counting algorithm for k-CNF formulas (OpenAI, 2026d, 2026f). For fixed k ≥ 2 and ν ≥ 20 declared Boolean variables, with M clauses, Theorem 1.1 of the revised manuscript states the following bound in bit operations (OpenAI, 2026d): (ETH-A)

\[(\nu + M)^{O_{k}(1)}\, 2^{O_{k}\left( \frac{\nu\log\log\nu}{\sqrt{\log\nu}} \right)}\]

The corresponding manuscript space bound is polynomial in ν + M. The Lean scope document instead reports exact counting on canonically encoded k-CNF inputs at fixed k, with the following time bound (OpenAI, 2026e): (ETH-B)

\[\left( \ell_{CNF} + 1 \right)^{O_{k}(1)}\, 2^{O_{k}\left( \frac{\nu\left( \log\log\nu \right)^{2}}{\sqrt{\log\nu}} \right)}\]

The reported formal machine uses polynomially many tape cells in the encoded input length ℓ\textsubscript{CNF}. Here ν denotes the number of Boolean variables under the respective statement\textquotesingle s encoding convention; M is the clause count, ℓ\textsubscript{CNF} is the bit length of the CNF encoding (denoted L in the Lean scope), n = \textbar enc(I)\textbar{} is the TSP input length, and N is the city count. A correspondence between declared and encoded variables must be justified when comparing the two statements. The explicit exponential factor in (ETH-B) has an additional log log ν factor relative to (ETH-A); these are reported upper bounds, not measured runtimes. As reported in the October 26 release notes, an external group involving Russell Impagliazzo, Ramamohan Paturi, and Ryan Williams was to examine the proof (OpenAI, 2026f). The current status of that review is a separate scientific-horizon check.

The October 25 manuscript also reports a sharper sparse-formula bound when M is at most Dν for fixed D \textgreater{} 0: the exponent is of order ν divided by the square root of log ν, with a polynomial factor in ν + M and constants depending on k and D (OpenAI, 2026d, 2026e). This restricted case must be distinguished from (ETH-A) and the Lean scope (ETH-B); any use of sparsification must account for its transformation and overhead. It does not yield a TSP lower bound or establish a new GCT-STL transfer theorem.

For ETH, a successful formal check would certify only the formalized proposition under its stated hypotheses, not automatically the strongest bound communicated in a preprint. The statement audit must examine the exact encoding of k-CNF formulas, the counting versus decision interface, the machine model, the bit-operation accounting, quantifier domains and the relation between formal complexity bounds and standard ETH. The differing published upper bounds are a reason for targeted correspondence review; by themselves they neither validate nor invalidate the announcement (OpenAI, 2026d--f).

Exact counting yields SAT decision by testing whether the count is positive. The count for ν Boolean variables has at most ν + 1 binary digits; this test adds polynomial overhead, not a new exponential factor. The inference to standard ETH still requires the stated encoding and deterministic cost-model correspondence and subexponential input-size overhead; it does not transfer automatically to TSP or to arbitrary NP languages under polynomial-time reductions.

The reported review by external specialists, including Russell Impagliazzo, Ramamohan Paturi and Ryan Williams, underscores the distinction between kernel validity, theorem-statement fidelity and independent scientific acceptance. System IV prepares formal objects and auditable dependencies; it does not confer independent community acceptance merely through successful compilation (OpenAI, 2026f; González, 2026a).

The adequacy requirement underlying RAP provides a useful methodological analogy for ETH statement verification, but not a direct application of an established GCT-STL transfer theorem to Lean. The relevant chain is the intended natural-language ETH statement, the exact formal proposition and its assumptions, the kernel-checked proof object, and the claimed computational conclusion. A statement-correspondence audit must check quantifiers, fixed clause width k, instance-encoding length ℓ\textsubscript{CNF} (called L in the referenced Lean scope), the number of variables ν, the clause count M, machine and bit-cost models, and the transformation from exact counting to SAT decision. A formal proof of a particular subexponential bound does not by itself certify a stronger headline bound or every interpretation of standard ETH. In G-V\&V, PVV-3 addresses statement correspondence; PVV-5 semantic adequacy; PVV-6 inferential transfer; and PVV-7 formal derivation under recorded assumptions. The external status of the 2026 ETH claim remains subject to an independent scientific-horizon check before publication.

Scientific-horizon update (cutoff: 24 November 2026). Hamed Hatami\textquotesingle s lecture notes dated 18 November 2026 present Ryan O\textquotesingle Donnell\textquotesingle s sparse-permanent reworking of the argument announced by OpenAI; they describe a deterministic subexponential-time approach for counting satisfying assignments of 3-SAT through sparsification and a sparse-matrix permanent reduction (Hatami, 2026). A 19 November institutional report by UC San Diego describes the community examination of separate ETH claims by OpenAI and Anthropic (Kane, 2026). The organizers explicitly distinguish their participation from certification (Impagliazzo et al., 2026). The sources inspected up to 24 November 2026 do not establish a completed independent verdict on the strongest bound. The Anthropic announcement is noted here as a distinct reported claim; its proof and formalization are outside the scope of this paper. The general manuscript and Lean-scope bounds are given explicitly in (ETH-A) and (ETH-B), respectively (OpenAI, 2026d, 2026e). These technical expositions and formalization records strengthen the material available for expert examination, but do not themselves establish completed independent community acceptance of the strongest announced claim. The exact encoded statement, bit-cost model, counting-to-decision step and size parameters must remain auditable separately; refuting ETH would not, by itself, resolve P versus NP.

\section{10. Human--AI Mathematical Knowledge, A\_AI and G-V\&V Scientific Governance}\label{humanai-mathematical-knowledge-a_ai-and-g-vv-scientific-governance}

\subsection{10.1 Knowledge Generation, Justification and Understanding}\label{knowledge-generation-justification-and-understanding}

A fundamental distinction in AI-assisted mathematics is that automated generation of a conjecture or derivation is not equivalent to human understanding, independent justification, or collective recognition of mathematical knowledge. AI may increase the number of plausible lemmas, candidate proofs and pathways that a team can explore; that increase changes the economics of discovery, not the logical standard of a theorem.

A credible human--AI division of labor therefore assigns separate roles to the formulation of fruitful questions, the search for solutions, the verification of formal proof objects, the evaluation of correspondence between natural-language claims and encoded propositions, the interpretation of mathematical importance, and the communication of uncertainty. These are \textbf{epistemological and gnoseological hypotheses about scientific practice}, not theorems of computational complexity. The human research community retains responsibility for deciding whether a technically valid construction resolves the problem it was intended to address, whether its assumptions are non-vacuous, and whether its novelty and provenance have been documented.

The distinction between provenance of discovery, validity of proof, and attribution of intellectual responsibility is especially important when machine-produced texts outpace human scrutiny. What matters is not whether an AI system can generate a convincing argument, but whether a governed chain of falsifiable and independently auditable transitions can transform that argument into reliable scientific understanding.

\subsection{10.2 A\_AI and G-V\&V as Transversal Layers}\label{a_ai-and-g-vv-as-transversal-layers}

The transversal AI-Assisted Neuro-Symbolic layer (A\_AI) supports all four scientific systems without becoming a fifth substantive system. It can generate candidate definitions, code, counterexamples, Lean statements and adversarial proof attempts; it does not self-certify its scientific claims. G\_V\&V, the other transversal layer, governs statement boundaries, independent evidence review, reproducibility, version control and publication decisions. This division explicitly separates discovery assistance from authority over theorem validation (González, 2026a).

The transversal A\_AI layer operates as an instrument for hypothesis formation, code and proof search, and adversarial falsification across Systems I--IV; it is not a fifth scientific system. The G-V\&V governance layer establishes source registration, explicit claim boundaries, external evidence appraisal, double statement audits, reproducibility controls and editorial release decisions. These responsibilities remain separate even when the same AI technology assists different stages of the research (González, 2026a).

\subsection{\texorpdfstring{10.3 Adversarial PROVE(T) ∥ BREAK(T) Workflow}{10.3 Adversarial PROVE(T) || BREAK(T) Workflow}}\label{adversarial-provet-breakt-workflow}

Contemporary large language and reasoning models possess a remarkable capacity to articulate technically plausible narratives; in complex mathematical projects, however, this introduces the danger of propagating flawed premises or circular definitions across dozens of modules. GCT-STL neutralizes this risk by replacing monolithic search with a governed cycle of auditable transitions (González, 2026a; Institute of Electrical and Electronics Engineers, 2025; Oberkampf \& Roy, 2010):

CONJECTURE → DISCOVER → BREAK ∥ PROVE → FORMALIZE → REPRODUCE → AUDIT → RELEASE

For each critical proposition T, the transversal A\_AI layer supports deliberately opposing workflows PROVE(T) ∥ BREAK(T). The former searches for a derivation and its supporting lemmas; the latter looks for small-N counterexamples, countermodels, hidden instance-generator dependence, degeneracies, non-uniform assumptions, spurious effects of ablation or violations of established complexity barriers. Neither AI-generated proof sketches nor adversarial tests certify theorem-level obligations without independent validation.

\subsection{10.4 Statement Fidelity and the Double Statement Audit (PVV-3)}\label{statement-fidelity-and-the-double-statement-audit-pvv-3}

At the core of this architecture operates the Double Statement Audit (PVV-3) defined in Paper I-A (§3.3 and §7.1). Prior to proof search, the Mathematical Statement Audit verifies that the human proposition T contains the exact quantifiers, size variables (n = \textbar x\textbar{} versus N or ν), and required hypotheses. After encoding in Lean 4, the Formal Statement Correspondence Audit verifies that the mechanized theorem T′---including its implicit types and imports---faithfully corresponds to T rather than to a vacuous simplification. As the documented corrections to the 2026 collection and the distinct formal scope of ETH illustrate (OpenAI, 2026e, 2026f), kernel correctness (PVV-7) is never synonymous with statement fidelity (PVV-3) or inferential adequacy (PVV-6).

\subsection{10.5 ETH as a G-V\&V Governance Stress Test}\label{eth-as-a-g-vv-governance-stress-test}

The ETH episode illustrates the operational necessity of this separation: the manuscript claim, the particular Lean theorem, the trusted kernel derivation and independent mathematical acceptance are distinct evaluation objects. The detailed asymptotic-scope comparison is presented in §9.2; G-V\&V governs the correspondence audit without claiming that the current evidence certifies a refutation of ETH or a proof of P ≠ NP.

\section{11. Conclusion: AI-Assisted Mathematical Knowledge and Scientific Governance}\label{conclusion-ai-assisted-mathematical-knowledge-and-scientific-governance}

The announced ETH result is discussed as a preprint claim subject to expert scrutiny, not as a mathematical theorem accepted by the community. The proposed GCT-STL route F1/F2 does not assume ETH; nevertheless F1 and F2 remain open obligations and F4 is conditional. Neither the empirical diagnostics of System III nor the formal kernel checks of System IV establish P ≠ NP without the required universal and semantic correspondence theorems. The essential contribution of this position paper is a scientifically governed architecture for finding, evaluating, contextualizing and reporting mathematical claims (González, 2026a).

The ETH episode clarifies a general lesson: rapidly generated mathematical claims must be separated into the proposed natural-language theorem, any formalized statement, the proof term or analysis claimed to support it, and the independent evidence needed to establish scientific meaning. An eventual disproof of ETH would not by itself resolve P versus NP; it would instead require careful reassessment of claims whose premises genuinely depend on ETH.

The GCT-STL program offers a decomposable research response: System I defines source-audited mathematical representations, System III tests finite patterns and seeks refutations, System II owns universal claims about complexity, and System IV checks precise formal statements. A\_AI supports the discovery process across the architecture, whereas G\_V\&V imposes evidence, statement-audit and publication boundaries. The two transversal layers are complementary: computational assistance increases the number of candidates; governance prevents candidates from being promoted into theorems without the required mathematical and semantic justification.

The GCT-STL program distinguishes the logical sufficiency of one NP-complete witness from the mathematical adequacy of its particular representation and from the inferential transfer required for a lower bound. TSP\textsubscript{dec} is an appropriate classical witness, but the pipeline to a materialized 3-CNF artifact and its provenance-controlled R0 tensor do not automatically exclude polynomial-time deciders. F1 must connect classical polynomial-time computation to a total, polynomial-cost STL realization; F2 must establish the relevant non-membership, using separately validated universal obstruction and transfer obligations where applicable. Their conjunction with the independent F3\textsubscript{std} premise is the conditional F4 route, not a proof that P ≠ NP. This distinction exemplifies the role of AI-assisted discovery under G-V\&V: representations, candidate patterns, mathematically justified inferences, independent verification and publication claims have different epistemic statuses.

RAP clarifies why mathematical representation and scientific inference must remain separate even when AI-assisted discovery or a formally verified development suggests a compelling result. Within GCT-STL, a property of the canonical tensor R0 supports a computational lower-bound claim only through a proved, property-specific adequacy and transfer argument. By methodological analogy, interpreting a formal ETH claim requires independent correspondence between the intended mathematical statement, its exact formal encoding and its computational interpretation. Neither relation is granted by formal compilation or by the availability of structured data alone. This discipline reinforces the G-V\&V separation of discovery, semantic validation, inferential transfer and proof certification, while leaving F1 and F2 OPEN and F4 CONDITIONAL.

Paper I-A supplies the foundational representation and conditional F1--F4 route. Its F1 and F2 obligations remain open. This companion article therefore contributes an epistemological and methodological framework for mathematically responsible AI collaboration, not a proof of P ≠ NP.

\section{Disclosure of AI assistance}\label{disclosure-of-ai-assistance}

ChatGPT (OpenAI) assisted with literature-search planning, drafting and editorial revisions, mathematical statement comparison, document preparation and computational checks of the manuscript artifacts. Claude (Anthropic), including the KESTREL adversarial review workflow, provided additional AI-generated critiques. These outputs were treated as evidence to be checked rather than as independent human peer review or proof certification. The author is responsible for the final text, claims, citations and publication decisions. The author has reviewed the manuscript and illustrations and assumes responsibility for them. The available records do not establish the AI-tool provenance of every figure. This preprint has undergone author-led human validation and AI-assisted adversarial review, but not independent human peer review.

\section{About the Author}\label{about-the-author}

Renato R. González holds a bachelor's degree in mathematics and statistics from Pedro Henríquez Ureña University (UNPHU), Dominican Republic (1980), and a degree in Computer Programming and Statistics from the same institution (1975). He holds a master's degree in economics from the Pontifical Catholic University Madre y Maestra (PUCMM) (1999). With over 50 years of professional experience in teaching and research in Information Technology, software engineering, artificial intelligence, and data science, he is a Senior Lifetime Member of the IEEE Computer Society and the Computational Intelligence Society. He is Academic Coordinator of the Master\textquotesingle s Program in Data Science and Principal Investigator of the CogniSofIA project at the Instituto Tecnológico de Santo Domingo (INTEC).

Email: \href{mailto:renato.gonzalez@intec.edu.do}{\nolinkurl{renato.gonzalez@intec.edu.do}}

\end{document}